\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage{microtype,tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathcal E}\newcommand{\Oset}{\mathcal O}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cF}{\mathcal F}\newcommand{\cA}{\mathcal A}

\title{Sharp resource tradeoffs and stability\\in binary Sun representations}
\author{Robert Barritz\\\small Prepared with substantive AI assistance}
\date{Manuscript, edition 3, 21 October 2026\\[-2pt]\small DOI: \href{https://doi.org/10.5281/zenodo.23543231}{10.5281/zenodo.23543231}}
\begin{document}
\maketitle
\begin{abstract}
A binary pair-cost network on the three-hidden Sun graph defines a ternary
response by minimizing over its hidden variables. Fix six positive alternating
face margins of that response. We describe all presentations and the exact
tradeoffs among nine interaction magnitudes and twenty-eight competing-state
energy gaps. An elementary exchange argument forces a unique optimizer at
each even row. Twelve nonnegative parameters, with explicit complementarity
conditions, then describe every presentation modulo observable affine terms
and redistribution between edge tables. At a fixed optimizer center the Pareto
frontier is a point or a triangle: three groups of five resources share a
single unavoidable excess. We obtain every nonnegative weighted optimum and
every minimizing presentation, including zero weights and tied centers.
Finally we give exact nearest-optimum distances and attained all-budget
stability bounds in the essential parameters. The proofs are analytical;
explicit nonnegative tables realize the bounds. No computer enumeration is
used in any proof.
\end{abstract}
\noindent\textbf{Status.} These are candidate theorems supported by written proofs that
have not met AIM-R v2.5's established-status threshold. Publication does not
by itself establish mathematical correctness.
No human mathematician has examined this work, and no proof-assistant
formalization is claimed. The supporting Verification and Reproducibility
Report distinguishes written proofs, exact diagnostic checks and AI reviews.
\tableofcontents
\section{The question and the mathematical mechanism}
An optimal graph need not have unique parameters. Even when a ternary response
requires the three-hidden Sun graph, its interaction strengths and hidden-state
energy separations can vary. Making one of those quantities as small as
possible can force another to increase. The question here is to describe
these tradeoffs exactly, and to determine what a small weighted objective
deficit tells us about the parameters of a presentation.

The central mechanism has three steps. First, exchanges of hidden assignments
cancel edge-table entries and force the four preferred optimizers into a
labelled claw. Second, that structure gives nonnegative coordinates for every
presentation. The full vector of quantities to be minimized is affine in
those coordinates. Third, all unavoidable Pareto excess is allocated among
three nonnegative numbers with prescribed sum. Weighted minimization and
stability reduce to allocation and transfer of this mass. The response
constraints are not convex, so it remains essential to prove that each
proposed allocation or correction actually satisfies them.

\subsection{The literal graph and the fixed data}
There are observed bits $X=(X_1,X_2,X_3)$ and hidden bits
$Z=(Z_1,Z_2,Z_3)$. The graph has spokes $X_iZ_j$ for $i\ne j$ and the
three hidden edges $Z_jZ_k$. Thus $Z_i$ is the hidden vertex \emph{not}
adjacent to $X_i$. This convention is used throughout.
Each edge $e$ has a finite real $2\times2$ table $T_e$, and
\[
 H_T(X,Z)=\sum_e T_e((X,Z)|_e),\qquad F_T(X)=\min_{Z\in\{0,1\}^3}H_T(X,Z).
\]
A \emph{presentation} is a family $T=(T_e)$ of nine such tables.
Signed cells are allowed in lower bounds and the classification. Attainers
can always be chosen with nonnegative cells. There are no infinite penalties.
In graph-theoretic terms the underlying graph is the $3$-sun.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15,every node/.style={circle,draw,inner sep=3pt}]
\node (z1) at (0,1.6) {$Z_1$};\node (z2) at (-1,0) {$Z_2$};\node(z3) at (1,0) {$Z_3$};
\node[fill=gray!15] (x1) at (0,-1) {$X_1$};
\node[fill=gray!15] (x2) at (1.65,1.3) {$X_2$};
\node[fill=gray!15] (x3) at (-1.65,1.3) {$X_3$};
\draw(z1)--(z2)--(z3)--(z1);\draw(x1)--(z2) (x1)--(z3);
\draw(x2)--(z1) (x2)--(z3);\draw(x3)--(z1) (x3)--(z2);
\end{tikzpicture}
\caption{The Sun: each observed vertex sees two hidden vertices. The hidden
vertices form a triangle. The theorem concerns exactly this labelled graph.}
\end{figure}

Let $\E=\{000,011,101,110\}$ and $\Oset=\{001,010,100,111\}$.
For $i\in\{1,2,3\}$ and $b\in\{0,1\}$ prescribe
\begin{equation}\label{eq:margins}
 \gamma_{i,b}=\sum_{o\in\Oset:o_i=b}F_T(o)-\sum_{q\in\E:q_i=b}F_T(q)>0.
\end{equation}
Since the two faces $X_i=0$ and $X_i=1$ partition the cube, every response
satisfies the identity
\begin{equation}\label{eq:sum}
 \gamma_{i,0}+\gamma_{i,1}=S>0.
\end{equation}
Thus \eqref{eq:sum} is not an extra hypothesis. Our data are any six
positive real numbers with a common pair sum $S$.
We fix these margins, rather than all eight response values or any edge cells.

\begin{lemma}[The freedom left by the margins]\label{lem:affine}
Two ternary tables have the same six margins if and only if their difference
is an observable affine function $c+\sum_i a_iX_i$.
\end{lemma}
\begin{proof}
Write their difference uniquely as a multilinear polynomial on the Boolean
cube. Affine terms cancel from every alternating face sum. On the face
$X_i=0$, that sum is minus the coefficient of $X_jX_k$. Vanishing of the
three such margins kills all quadratic coefficients. On $X_i=1$ the remaining
sum is the cubic coefficient, so it too vanishes. The converse follows by
the same cancellation.
\end{proof}
This freedom is important: a nonnegative realization can change the response's
constant part while keeping every quantity studied here unchanged. None of
our table-correction bounds promises preservation of a fixed absolute response.

\subsection{The quantities to be minimized}
For an edge table define its mixed difference
$J_e=T_e(0,0)+T_e(1,1)-T_e(0,1)-T_e(1,0)$. We minimize $|J_e|$,
not the sum or largest value of its four cells. Theorem~\ref{thm:claw}
will show that each even row $q$ has a unique hidden optimizer $B(q)$.
For a nonempty set $G\subseteq[3]$ define the relative competing-state gap
\begin{equation}\label{eq:gap}
 D(q,G)=H_T(q,B(q)\mathbin\oplus\mathbf1_G)-H_T(q,B(q)).
\end{equation}
The symbol $\oplus$ denotes coordinatewise addition modulo two.
There are nine interaction magnitudes and $4\cdot7=28$ gaps. Their
\emph{resource vector} is $V(T)\in\R^{37}$. An index such as $(q,G)$
always refers to the same observed row and hidden flip coordinates, even
when the presentation's center changes.

We use the usual coordinatewise Pareto order: a feasible vector is
Pareto-minimal if no different feasible vector is coordinatewise smaller.
For weights $\omega_o\ge0$ the objective is
$C_\omega(T)=\sum_o\omega_o V_o(T)$.
Zero weights are permitted; minimizers then need not be Pareto-minimal.

The two types of resource answer different questions. The magnitude $|J_e|$
is the coefficient of the genuine pair interaction after unary terms are removed;
large values require a larger range of costs in that table. The gaps in (3)
measure how well the preferred hidden state is separated from competing states.
For example, if every state's energy at a fixed observed row changes by less
than half its smallest competing-state gap, that row's preferred optimizer
survives. The question is whether interaction strengths and these separations
can all be made small together while the six observable margins stay fixed.
The answer will be a three-way allocation of an unavoidable excess.

\subsection{Contribution and context}
Pairwise hidden-variable representations belong to the theory of
pseudo-Boolean quadratization \cite{Anthony}. Tropical graphical-model
geometry and hidden-variable inference are developed in \cite{Cueto};
related three-bit model and decomposition geometry appears in
\cite{Seigal,Sonthalia}. The Sun here has interacting hidden vertices and
uses a minimum over hidden energies, rather than probabilistic marginalization.
We do not claim novelty for multilinear normalization, polyhedral
parameterizations, Pareto scalarization or linear error bounds.

Hoffman's error bound \cite{Hoffman} and weak sharp minima
\cite{BurkeFerris} provide classical context for deficit-to-distance estimates.
Uniform weak sharpness in multiobjective optimization is studied in
\cite{Hu}; a Pareto error bound as a general concept is not new here.
Representing functions as minima over auxiliary variables of binary costs is
the subject of expressive-power and graph-cut representability results
\cite{Zivny,KZ,Iwamasa}. Exact Hoffman constants are studied in
\cite{PVZ}; Lipschitz moduli of linear-programming optimal values are
computed in \cite{GCPT,CGKP}.

The contribution sought here is the exact Sun-specific representation,
the three-group allocation law, the complete minimizing families, and
attained distance moduli with explicit feasible corrections. The feasible
set is a particular nonconvex union of polyhedra. Our stability question
holds the margin data and weights fixed and measures distance to their
exact optimal presentations, rather than varying an LP's data. The cited
general results provide context and are not proof premises. The targeted
literature audit found no equivalent complete statement in the inspected
sources; it does not establish historical priority. The proofs below do
not invoke these general error-bound theorems.

The compression and approximation companion papers \cite{Compression,Capacity}
motivate this graph and the margin convention. No theorem of either paper is
a premise of the proofs here. Sections~\ref{sec:exchange}--\ref{sec:coordinates}
supply the structural argument and the exact parameterization in full.
Readers familiar with that structure may proceed to the allocation theorem
in Section~\ref{sec:frontier}, then to the complete minimizers and stability.

\subsection*{Notation at a glance}
The table is a reference for the definitions introduced in the indicated sections.
\begin{center}\small
\begin{tabular}{p{.25\linewidth}p{.61\linewidth}}
\toprule Symbol & Meaning \\ \midrule
$T=(T_e)$; $H_T,F_T$ & Edge-table presentation; full energy and observed response (Section 1) \\
$\gamma_{i,b}$; $S$ & Positive face margins and their common opposite-face sum \\
$B(q)$; $r,h$; $L_i$ & Preferred optimizer; claw center and its hidden state; leaf row (Section 2) \\
$b_j,A_{ij},D_{jk}$ & Hidden unary, spoke and hidden-pair coefficients (Section 3) \\
$D(q,G)$; $J_e$ & Competing-state energy gap and mixed pair difference (Section 1) \\
$n_i,f_i,F_\Sigma$ & Near and opposite margins; $F_\Sigma=\sum_i f_i$ (Section 3) \\
$a_i,\alpha_i,K,\kappa$ & Residual thresholds; positive parts; $K=S-F_\Sigma$, $\kappa=K_+$ \\
$\delta_i,\xi_{ij},y_i$; $Y,e_Y$ & Twelve nonnegative coordinates; $Y=\sum_i y_i$, $e_Y=Y-\kappa$ \\
$\mathcal G_{r,i},\mathcal Q,\mathcal S_r$ & Resource groups, selected resources and global eligibility (Section 4) \\
$B_r,B$; $\mathcal R_*$ & Local/global weighted values; winning centers (Sections 4--5) \\
$P_i,Q_{ij},W_i,\eta,\lambda$ & Nonnegative objective coefficients (Section 5) \\
$I,J$; $m_I,m_J,N_I$ & Minimum-weight and other triangle indices; their masses and $|I|$ (Section 6) \\
$\mathcal A_r$; $\dist_1,\dist_\infty$ & Exact local optimal set and distances in essential coordinates \\
$t_*$; $H_\nu(s)$ & Minimum feasible maximum-norm radius; largest distance at budget $s$ \\
$\rho,\chi,\Lambda$; $\Delta_*$ & Cost-to-distance rates; first losing-center threshold (Section 6) \\
\bottomrule
\end{tabular}\end{center}

\section{Why the preferred optimizers form a claw}\label{sec:exchange}
An exchange proves an inequality without knowing the values of the edge
tables: choose hidden assignments on odd rows so that their edge-cell
multisets equal those on even rows. The assigned odd energy equals the even
optimum energy, whereas the true odd minimum can only be smaller. A strict
positive margin rules out such an exchange. This argument works with signed
real cells as well as nonnegative ones.

For each $i$, let $\tau_i$ flip the two coordinates other than $i$.
On the four-element set $\E$ it is a fixed-point-free translation;
$\tau_1\oplus\tau_2\oplus\tau_3=0$.
Its two pairs form a matching $M_i$.
\begin{theorem}[Unique labelled optimizer claw]\label{thm:claw}
For every presentation satisfying \eqref{eq:margins}, there are an even row
$r$ and a hidden state $h$ such that all four even-row optimizers are unique
and
\begin{equation}\label{eq:claw}
 B(r)=h,\qquad B(r\oplus\tau_i)=h\oplus e_i\quad(i=1,2,3).
\end{equation}
Here $e_i$ is the $i$th unit vector. The row $r$ is the center.
\end{theorem}
We give the combinatorial proof because it explains the subsequent
coordinates and avoids an optimizer enumeration.

\begin{lemma}[One-face constraint]\label{lem:oneface}
Choose one optimizer $B(q)$ at each even row, and put $\varphi_i(q)=B_i(q)$.
Then
\begin{equation}\label{eq:oneface}
 \varphi_i(q)=\varphi_i(q\oplus\tau_i)\ \Longrightarrow\
 \varphi_j(q)\ne \varphi_j(q\oplus\tau_i)\quad\hbox{for both }j\ne i.
\end{equation}
\end{lemma}
\begin{proof}
Write $q'=q\oplus\tau_i$ and let $j,k$ be the other indices.
If the optimizers agree at $i$ and at least one of $j,k$, give odd rows
$o=q\oplus e_k$ and $o'=q\oplus e_j$ the hidden assignments
\[
 (\varphi_i(q),\varphi_j(q'),\varphi_k(q)),\qquad(\varphi_i(q),\varphi_j(q),\varphi_k(q')),
\]
in coordinate order $i,j,k$. Every spoke-cell multiset agrees with that
of $(q,B(q)),(q',B(q'))$: the observed $i$ coordinate is fixed, and the
other observed coordinates are paired with the indicated copied hidden bits.
The triangle edges incident to $Z_i$ agree because $\varphi_i(q)=\varphi_i(q')$.
On $Z_jZ_k$, crossing the two pairs has no effect on the multiset when
either coordinate is equal. Thus the two sums of assigned energies are
identical. Taking odd minima gives $\gamma_{i,q_i}\le0$, a contradiction.
\end{proof}

Call a Boolean column on $\E$ balanced if it takes each value twice.
Every even-weight column is either constant or balanced. A balanced
column is constant on exactly one matching $M_s$ and flips on the other
two; equivalently it has the form $c\oplus q_s$. Indeed its two equal-value
pairs are one of the three matchings of four elements.

\begin{lemma}[The even-column alternatives]\label{lem:columns}
If columns satisfying \eqref{eq:oneface} include an even-weight column,
they have one of the following forms:
\begin{enumerate}
\item For some $i\ne j$, $\varphi_i(q)=c_i\oplus q_j$ and
$\varphi_j(q)=c_j\oplus q_i$, while the remaining column is arbitrary.
\item All columns are balanced, with $\varphi_i(q)=c_i\oplus q_{\sigma(i)}$,
where $\sigma$ is the identity or a three-cycle.
\end{enumerate}
We call the first form a \emph{crossed pair} $(i,j)$ and the second the
\emph{permutation alternative} (the \emph{identity case} when $\sigma$ is
the identity). For either form, if $i,j,k$ are distinct then
\begin{equation}\label{eq:multiset}
 \{(\varphi_i(q),\varphi_j(q\oplus\tau_k)):q\in\E\}
 =\{(\varphi_i(q),\varphi_j(q)):q\in\E\}
\end{equation}
as multisets.
\end{lemma}
\begin{proof}
We first note a consequence of \eqref{eq:oneface}: if $j\ne i$ and $\varphi_j$
is constant along $\tau_i$, then $\varphi_i$ must flip along $\tau_i$.
Otherwise an agreeing pair for $\varphi_i$ would require $\varphi_j$ to differ.

If $\varphi_i$ is constant, the other two columns flip along $\tau_i$ and so
are balanced. They also flip along their own translations by the preceding
observation. Their constant matchings must therefore be $M_k$ and $M_j$,
respectively, giving the first alternative.

Otherwise start with a balanced $\varphi_i$ and let $M_s$ be its constant matching.
If $s=i$, the other columns flip along $\tau_i$ and are balanced, with
constant matchings in $\{M_j,M_k\}$. If $\varphi_j$ is constant on $M_j$,
\eqref{eq:oneface} forces $\varphi_k$ constant on $M_k$: the identity case.
If $\varphi_j$ is constant on $M_k$, $\varphi_k$ cannot also be constant there, so
it is constant on $M_j$: a crossed pair.
If instead $s=j\ne i$, the observation forces $\varphi_j$ to flip along
$\tau_j$. Its constant matching is $M_i$ or $M_k$. The first gives a
crossed pair. In the second, the same observation forces $\varphi_k$ to flip
along $\tau_k$, so its constant matching is $M_i$ or $M_j$. These give
the three-cycle or another crossed pair. This exhausts the cases. Here is the case division in compact form;
$s_j$ denotes the index of the constant matching of a balanced column.
\begin{center}
\begin{tabular}{p{.24\linewidth}p{.39\linewidth}p{.24\linewidth}}
\toprule
Initial even column & Forced remaining pattern & Alternative \\
\midrule
$\varphi_i$ constant & $s_j=k$, $s_k=j$ & Crossed pair $(j,k)$ \\
$\varphi_i$ balanced, $s_i=i$ & $(s_j,s_k)=(j,k)$ or $(k,j)$ & Identity or crossed pair \\
$\varphi_i$ balanced, $s_i=j\ne i$ & $s_j=i$, or $s_j=k$ followed by $s_k=i$ or $j$ & Crossed pair or three-cycle \\
\bottomrule
\end{tabular}
\end{center}

For \eqref{eq:multiset} use two facts. If either column is invariant under
$\tau_k$, reindexing $q$ proves the identity. Two balanced columns with
different constant matchings take all four ordered pairs once, and translating
one preserves this uniform multiset. In a crossed pair $i,j$, its edge with
the remaining column uses a translation under which the crossed column is
invariant; the edge between the crossed columns uses the second fact.
In the permutation alternative every pair has different constant matchings.
Thus all three identities hold, including when the arbitrary column is
constant or not affine.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:claw}]
If any column had even weight, give every odd row $o$ the assignment
$Z_i(o)=\varphi_i(o\oplus e_i)$. The even row $o\oplus e_i$ agrees with $o$
at both observed neighbors of $Z_i$, so each spoke multiset is preserved.
On hidden edge $ij$, setting $q=o\oplus e_i$ gives the pair
$(\varphi_i(q),\varphi_j(q\oplus\tau_k))$, whose multiset is preserved by
Lemma~\ref{lem:columns}. All nine energy sums cancel, and hence
$S\le\sum_o H_T(o,Z(o))-\sum_qH_T(q,B(q))=0$, a contradiction.

Every column has odd weight. Complement each hidden bit as necessary so
that its column is the indicator of one exceptional row $s_i$.
The rows $s_i$ are distinct: if $s_i=s_j$, the pair of $M_i$ missing
that row would have both columns constant, contrary to
\eqref{eq:oneface}. On the pair of $M_i$ missing $s_i$, each of the
other indicators must flip. The pair is therefore $\{s_j,s_k\}$.
Writing $r$ for the fourth row, the other pair is $\{s_i,r\}$, so
$s_i=r\oplus\tau_i$. This is exactly \eqref{eq:claw} after undoing
the hidden complements.

Finally suppose an even row had two optimizers. Hold the other three
choices fixed and use the two choices in turn. In a hidden coordinate
where they differ, the column weight changes parity. Both choices would
have to give odd-weight columns, which is impossible. This proves uniqueness.
\end{proof}

The strictness of all six margins is used in the one-face contradiction.
The theorem is not extended here to zero margins. It concerns the literal
Sun, not a classification of arbitrary interaction graphs.

\section{Twelve coordinates for every presentation}\label{sec:coordinates}
Fix an actual center $r$ and complement observed bits by $r$ and hidden bits
by $h=B(r)$. In this local coordinate system the center is $000$ and the
leaf $L_i=\tau_i$ has optimizer $e_i$. Since $r$ is even, this preserves
the odd/even face convention. Put
\begin{equation}\label{eq:parameters}
\begin{gathered}
 n_i=\gamma_{i,r_i},\qquad f_i=S-n_i,\qquad F_\Sigma=f_1+f_2+f_3,\\
 K=S-F_\Sigma,\qquad \kappa=K_+,\qquad a_i=f_j+f_k-S,\qquad\alpha_i=(a_i)_+.
\end{gathered}
\end{equation}
Here and below an expression with $i,j,k$ distinct uses the other two
indices for $j,k$. The $n_i$ are margins on faces through the center,
and $f_i$ are the opposite margins. In particular all lie in $(0,S)$.

After removing an observable affine term, every energy has the unique form
\begin{equation}\label{eq:energy}
 H_0(X,Z)=\sum_i b_iZ_i-\sum_{i\ne j}A_{ij}X_iZ_j
                      +\sum_{j<k}D_{jk}Z_jZ_k.
\end{equation}
The signs in this display are initially a convention; the proof below
shows that $b_i,A_{ij},D_{jk}$ are positive.

\begin{theorem}[Exact feasible coordinates]\label{thm:coordinates}
Every presentation with these margins and this center is described, modulo
observable affine terms and energy-preserving redistribution between tables,
by twelve nonnegative coordinates, and distinct coordinates give distinct
normal forms \eqref{eq:energy} (the inverse is \eqref{eq:inverse} below)
\[
 \theta=(\delta_1,\delta_2,\delta_3,(\xi_{ij})_{i\ne j},y_1,y_2,y_3).
\]
Set $d_i=\alpha_i+\delta_i$, $Y=\sum_i y_i$ and
$v_j=\sum_{i\ne j}\xi_{ij}$. Its coefficients are
\begin{equation}\label{eq:coeff}
 b_j=n_j+v_j,\qquad A_{ij}=n_j+d_i+\xi_{ij},\qquad
 D_{jk}=f_i+d_i+y_i.
\end{equation}
The coordinates can also be extracted directly from an energy polynomial:
put $l_i=A_{ji}+A_{ki}-b_i$, $w_i=l_i-n_i$, and then
\[
 d_i=(w_j+w_k-w_i)/2,\quad
 \delta_i=d_i-\alpha_i,\quad
 \xi_{ij}=A_{ij}-n_j-d_i,\quad y_i=D_{jk}-f_i-d_i.
\]
Thus the parametrization can be used in either direction without consulting
software or the later inverse from measured resources.
The exact feasible set $\cF_r$ is given by
\begin{align}
 &\delta_i,\xi_{ij},y_i\ge0,\qquad Y\ge\kappa,\label{eq:nonneg}\\
 &d_i\xi_{kj}\xi_{jk}=0\quad(i=1,2,3),\label{eq:products}\\
 &\min(d_1-a_1,d_2-a_2,d_3-a_3,y_1,y_2,y_3,Y-K)=0.\label{eq:saturation}
\end{align}
Every tuple in this set has a finite nonnegative table realization after
an allowed observable-affine addition to $H_0$, and
all even-row optimizers are exactly the stated claw.
\end{theorem}
The polynomial $H_0$ itself need not be a sum of nonnegative tables:
at uniform margins $1$, the zero allocation has
$H_0(011,e_1)=-1$. The nonnegative packing realizes its permitted affine
lift, not that negative absolute energy. The zero conditions are indispensable.
Coordinate nonnegativity alone gives an outer
polyhedron, not the space of presentations with the prescribed margins.

\begin{proof}
Write $l_i=A_{ji}+A_{ki}-b_i$, so the energy at leaf optimizer $e_i$ is
$-l_i$. On the near $i$-face assign both odd hidden states $e_i$;
comparison with the two even optimizers gives $b_i\ge n_i$.
Assigning both odd states zero instead gives $l_i\ge n_i$.
On the near $j$-face assign hidden zero to observed $e_i$ and hidden $e_j$
to observed $e_k$. Subtracting the even energies at $0$ and $\tau_j$
leaves $A_{ij}$, giving $A_{ij}\ge n_j$.
On the far $i$-face assign hidden zero to observed $e_i$ and hidden
$e_j+e_k$ to observed $111$. Subtracting the even energies at $\tau_j$
and $\tau_k$ leaves $D_{jk}$, giving $D_{jk}\ge f_i$.
Observable affine terms cancel from each comparison.

Write $l_i=n_i+w_i$, $b_i=n_i+v_i$ and $A_{ij}=n_j+u_{ij}$.
These added quantities are nonnegative and
$w_i=u_{ji}+u_{ki}-v_i$. Temporarily add the unique observable affine
term making the four even response values zero. At odd $e_i$ its value is
$(l_j+l_k-l_i)/2$, and at $111$ it is $(l_1+l_2+l_3)/2$.
The desired odd values in this normalization are
\[
 p_i=(n_j+n_k-n_i)/2,\qquad \psi=(F_\Sigma-S)/2.
\]
At $e_i$, turning $Z_i$ off strictly reduces energy because $b_i>0$
and its hidden interactions are positive. The remaining minimum is at
most zero. Comparing $p_i$ with the affine value gives
$d_i=(w_j+w_k-w_i)/2\ge0$, and hence $w_i=d_j+d_k$.
For clarity, at odd observed row $e_k$ the target hidden minimum in
the polynomial energy is $-d_k$. The hidden singleton $e_j$ has energy
$v_j-u_{kj}=u_{ij}-w_j=u_{ij}-d_i-d_k$.
Its residual above the target is therefore $u_{ij}-d_i$, proving
$u_{ij}\ge d_i$ for every $i\ne j$.
Define $\xi_{ij}=u_{ij}-d_i\ge0$; substitution gives $v_j=\sum_{i\ne j}\xi_{ij}$.

At $111$, the three hidden pair energies have residuals
$D_{jk}-f_i-d_i$ above $\psi$. Call them $y_i\ge0$.
The singleton residuals are $d_i-a_i$, and the triple residual is $Y-K$.
Thus $d_i\ge\alpha_i$ and $Y\ge\kappa$, proving necessity of
\eqref{eq:coeff}--\eqref{eq:nonneg}.

For exactness, list all remaining possible odd-state residuals.
At $e_i$ the four states with $Z_i=0$ have residuals
\[
 d_i,\quad\xi_{kj},\quad\xi_{jk},\quad
 \xi_{kj}+\xi_{jk}+f_i+y_i.
\]
The last is positive. Their minimum is zero exactly when
\eqref{eq:products} holds. States with $Z_i=1$ are strictly more costly.
At $111$ the seven nonempty-state residuals are exactly those in
\eqref{eq:saturation}. The empty-state residual is
$2S-F_\Sigma+\sum_i d_i>0$: for $F_\Sigma<2S$ this is immediate; for $F_\Sigma\ge2S$,
all $a_i$ are positive and the lower bound is $F_\Sigma-S>0$.
This proves the necessary and sufficient zero conditions.

The even-row gaps are all positive by Table~\ref{tab:resources} below;
their formulas follow by direct expansion of \eqref{eq:energy} and use
only \eqref{eq:nonneg}. Thus the assumed claw remains uniquely optimal.
A nonnegative packing, in cell order $00,01,10,11$, is
\begin{equation}\label{eq:packing}
 T_{X_iZ_j}=[0,b_j/2,A_{ij},b_j/2],\qquad
 T_{Z_jZ_k}=[0,0,0,D_{jk}].
\end{equation}
The two spokes incident to $Z_j$ contribute its unary coefficient $b_j$.
Their remaining terms are $A_{ij}X_i-A_{ij}X_iZ_j$, so the packing
has energy \eqref{eq:energy} plus an observable affine term. All cells
are nonnegative. Undoing the bit complements gives the physical presentation.
\end{proof}

\subsection{The complete resource table}
Let $\Xi=\sum_{i\ne j}\xi_{ij}$ and $e_Y=Y-\kappa\ge0$.
Table~\ref{tab:resources} lists every resource as its sharp individual
lower bound $\ell_{r,o}$ plus a nonnegative excess. In rows involving
$j$, also use the version with $j,k$ interchanged. Thus the multiplicities
are $6,3,3,3,1,3,6,6,3,3$, summing to $37$.
\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lll@{}}\toprule
Quantity & Individual bound $\ell_{r,o}$ & Excess\\\midrule
$|J_{X_iZ_j}|$ & $n_j+\alpha_i$ & $\delta_i+\xi_{ij}$\\
$|J_{Z_jZ_k}|$ & $f_i+\alpha_i$ & $\delta_i+y_i$\\
$D(r,\{i\})$ & $n_i$ & $v_i$\\
$D(r,\{j,k\})$ & $n_j+n_k+f_i+\alpha_i$ & $\delta_i+y_i+v_j+v_k$\\
$D(r,[3])$ & $3S+\sum_i\alpha_i+\kappa$ & $\sum_i\delta_i+\Xi+e_Y$\\
$D(L_i,\{i\})$ & $n_i+\alpha_j+\alpha_k$ & $\delta_j+\delta_k$\\
$D(L_i,\{j\})$ & $f_k$ & $\xi_{ij}+y_k$\\
$D(L_i,\{i,j\})$ & $n_i+\alpha_j$ & $\delta_j+\xi_{ij}$\\
$D(L_i,\{j,k\})$ & $F_\Sigma+\alpha_i+\kappa$ & $\delta_i+\xi_{ij}+\xi_{ik}+e_Y$\\
$D(L_i,[3])$ & $S+\alpha_i$ & $\delta_i+y_i+\xi_{ij}+\xi_{ik}$\\\bottomrule
\end{tabular}
\caption{All nine interactions and twenty-eight labelled gaps at center $r$.
The leaf is $L_i=r\oplus\tau_i$. Every bound is individually attained.}
\label{tab:resources}
\end{table}
For example, flipping $j,k$ at the center adds $b_j+b_k+D_{jk}$.
Substitution gives its displayed bound and excess. At leaf $L_i$,
flipping $j$ adds its conditional field together with $D_{ij}$;
the cancellations leave $f_k+\xi_{ij}+y_k$. The same expansion gives
the other rows. Positivity of $n_i,f_i,S$ and the displayed bounds
proves the strict even-row optimizer comparisons used above.

\begin{lemma}[Attaining allocations]\label{lem:attain}
Set $\delta=\xi=0$ and choose any $y\ge0$ with $Y=\kappa$.
Then \eqref{eq:products}--\eqref{eq:saturation} hold.
Consequently Table~\ref{tab:resources} gives sharp bounds, not merely
lower estimates.
\end{lemma}
\begin{proof}
Each product contains two zero $\xi$ factors and vanishes regardless
of which $\alpha_i$ are positive.
If $K\ge0$, $Y-K=0$; if $K<0$, $\kappa=0$ and every $y_i=0$.
Thus the saturation minimum is zero in all cases.
For any resource involving $y_i$, allocate mass to another coordinate.
All other excesses vanish automatically. This attains each individual bound.
\end{proof}

\begin{samepage}
\begin{example}[A nonuniform presentation off the frontier]\label{ex:coordinates}
Let $r=000$, $S=10$, $n=(8,7,9)$ and $f=(2,3,1)$. Then
$\alpha=0$ and $K=\kappa=4$. Choose
$\delta=(1,0,0)$, $\xi_{12}=2$, $\xi_{23}=1$, all other $\xi=0$,
and $y=(1,2,1)$. The three product zeros hold because each reverse
pair has a zero entry; $Y-K=0$ supplies saturation. Formula~\eqref{eq:coeff}
gives $b=(8,9,10)$, off-diagonal spoke coefficients
\[
 (A_{12},A_{13},A_{21},A_{23},A_{31},A_{32})=(10,10,8,10,8,7),
 \qquad(D_{23},D_{13},D_{12})=(4,5,2).
\]
Packing \eqref{eq:packing} is nonnegative. In lexicographic observed-row
order its response is
\[
 (0,15,18,25,19,27,28,38).
\]
The near-face
alternating sums are $8,7,9$ and the total alternating sum is $10$,
so the opposite margins are $2,3,1$ as required. For instance the first
near margin is $15+18-0-25=8$. This example keeps nonzero $\delta$
and $\xi$ coordinates; it is not only a frontier construction.
\end{example}
\end{samepage}

\section{The allocation law and simultaneous sharpness}\label{sec:frontier}
Fifteen resources in Table~\ref{tab:resources} fall into three disjoint
five-element groups. For distinct $i,j,k$ put
\begin{equation}\label{eq:groups}
 \mathcal G_{r,i}=\{|J_{Z_jZ_k}|,D(r,\{j,k\}),D(L_i,[3]),
                         D(L_j,\{k\}),D(L_k,\{j\})\}.
\end{equation}
The other twenty-two resources form no group. The significance of the
grouping is that, apart from its contribution to the total
excess $e_Y=Y-\kappa$, the coordinate $y_i$ occurs in exactly these five
resources. All other
excess there can be removed without worsening any resource.

\begin{theorem}[Fixed-center frontier and weighted value]\label{thm:pareto}
The complete fixed-center Pareto frontier consists of the vectors
\begin{equation}\label{eq:simplex}
 V_o=\ell_{r,o}+\begin{cases}y_i&o\in\mathcal G_{r,i},\\0&\text{otherwise},\end{cases}
 \qquad y\ge0,\quad\sum_i y_i=\kappa.
\end{equation}
It is a point if $\kappa=0$ and a triangle otherwise. For weights
$\omega_o\ge0$, let $W_{r,i}=\sum_{o\in\mathcal G_{r,i}}\omega_o$.
The exact minimum at center $r$ is
\begin{equation}\label{eq:branchvalue}
 B_r=\sum_o\omega_o\ell_{r,o}+\kappa\min_iW_{r,i}.
\end{equation}
Every assertion includes zero weights and ties.
\end{theorem}
\begin{proof}
For any feasible tuple choose $y'\le y$ with total $\kappa$:
use $y'=\kappa y/Y$ when $\kappa>0$, and $y'=0$ otherwise.
The allocation in Lemma~\ref{lem:attain} with $y'$ has every grouped
excess at most the old $y_i$ and all other excesses zero. It therefore
dominates the original vector. Conversely two allocation vectors can
dominate one another only if $y_i'\le y_i$ in all three triangle
coordinates. Equal totals force equality. If any feasible vector
dominated an allocation vector, reducing it to another allocation vector
would give the same conclusion. This proves the entire frontier.
Minimizing $\sum_iW_{r,i}y_i$ over that simplex gives
$\kappa\min_iW_{r,i}$, attained by concentrating the mass on any
minimum-weight group. Packing \eqref{eq:packing} realizes it.
\end{proof}

\begin{corollary}[Every selected mixed collection]\label{cor:mixed}
A selected set $\mathcal Q$ of interactions and labelled gaps is simultaneously
individually minimal at center $r$ if and only if $\kappa=0$, or $\mathcal Q$
misses an entire group $\mathcal G_{r,i}$. For $\kappa>0$, the three
maximal such collections have $32$ elements; the $125$ minimal
incompatible collections choose one member from each group.
\end{corollary}
\begin{proof}
A sharp member of each group forces all three $y_i$ to be zero, contrary
to $Y\ge\kappa>0$. If a group is missed, assign all mass to that group.
Every selected excess is then zero. The maximal collections are the three
group complements; minimal obstructions have $5^3$ choices. Every pair
is compatible. At $\kappa=0$ the zero allocation makes everything sharp.
\end{proof}
This is an existence result for the selected quantities. It does not require
every unselected quantity to be strictly larger than its bound.

\begin{example}[Individual minima do not add]\label{ex:allocation}
Take $S=10$, $\gamma_{i,0}=9$ and $\gamma_{i,1}=1$ for all $i$, and
center $r=000$. Then $n_i=9$, $f_i=1$, $\alpha_i=0$ and $\kappa=7$.
The six spoke bounds are $9$ and the three triangle bounds are $1$.
Their sum is $57$, but each group contains one triangle, so the least
sum of the nine interactions at this center is $57+7=64$. (Each other
center has $\kappa=0$ and sum $65$, so $64$ is also the global minimum.) Every allocation
$y_1+y_2+y_3=7$ attains $64$: for example $y=(7,0,0)$ gives triangle
magnitudes $(8,1,1)$. No presentation attains all three individual
triangle bounds together. This is the elementary source of the tradeoff.
\end{example}

\subsection{Allowing the center to vary}
We keep the thirty-seven physical labels fixed. Write
$\ell_o^*=\min_{r\in\E}\ell_{r,o}$. The finite minimization is explicit;
the following formulas are often convenient. Set
$m_i=\min(\gamma_{i,0},\gamma_{i,1})$, and at a fixed physical row $q$
put $t_i=\gamma_{i,q_i}$.
\begin{proposition}[Global individual bounds]\label{prop:globalbounds}
The individually attained global bounds are
\begin{align*}
 |J_{Z_jZ_k}|&\ge m_i,& |J_{X_iZ_j}|&\ge\max(m_j,m_k),\\
 D(q,\{i\})&\ge\min_{\ell} t_\ell,&
 D(q,\{j,k\})&\ge\max(t_i,\min(t_j,t_k)),\\
 D(q,[3])&\ge\max(S,\sum_i t_i-\max_i t_i).
\end{align*}
\end{proposition}
\begin{proof}
For a triangle, the local bound is $\max(f_i,F_\Sigma-S)$.
Choose $f_i=m_i$. The two parity-compatible choices of the other far
faces have sums adding to $2S$, so one sum is at most $S$ and gives
$F_\Sigma-S\le f_i$. A spoke has local bound $\max(n_j,f_k)$; choose both
involved faces smaller, with the last bit fixed by even parity.
At row $q$ the four local bounds for a singleton include $t_1,t_2,t_3$;
the remaining one is at least their minimum. For a double missing $i$,
the two centers $q$ and $q\oplus\tau_i$ give values at least $S$,
while the other two give $\max(t_i,t_j)$ and $\max(t_i,t_k)$.
Their minimum is the formula displayed. For a triple, its own-center
bound is at least $3S$ and the other three bounds are
$\max(S,t_j+t_k)$. Minimize over the missing index. All bounds are
attained by the local allocations, which proves global sharpness.
\end{proof}

\begin{theorem}[Global frontier, value and mixed sharpness]\label{thm:global}
The global Pareto frontier is the disjoint union of the four local
frontiers \eqref{eq:simplex}. At most one is a triangle; the others are
points. The global weighted minimum is $B=\min_{r\in\E} B_r$.
Let $\mathcal S_r=\{o:\ell_{r,o}=\ell_o^*\}$. A selected collection $\mathcal Q$ is
simultaneously globally sharp exactly when some even $r$ satisfies
\begin{equation}\label{eq:eligibility}
 \mathcal Q\subseteq\mathcal S_r,\qquad
 \kappa_r=0\ \hbox{or}\ \mathcal Q\cap\mathcal G_{r,i}=\varnothing
 \ \hbox{for some }i.
\end{equation}
This is a complete criterion, including all equal-margin cases.
\end{theorem}
\begin{proof}
For $r'=r\oplus\tau_i$, the near-margin sums obey
$\sum n(r)+\sum n(r')=2S+2n_i(r)<4S$.
They cannot both exceed $2S$, which would be needed for both $\kappa$'s
to be positive. At a point of $r$'s frontier, $D(r,[3])\ge3S$.
On every other center's frontier the same row is a leaf and its triple
gap is $S+\alpha_i+y_i<2S$. Indeed if $\kappa=0$ then $y=0$ and
$\alpha_i<S$; if $\kappa>0$ then $F_\Sigma<S$, all $\alpha=0$ and
$y_i\le\kappa<S$. These two row-triple coordinates prevent
cross-center domination in both directions. Every other feasible
presentation is dominated by its own local frontier, proving the union.
Minimizing separately proves the value formula.
If a physical quantity is globally sharp at center $r$, its local bound
must equal the global one. Subject to this necessary eligibility condition,
Corollary~\ref{cor:mixed} is necessary and sufficient. This proves
\eqref{eq:eligibility}, without enumerating subsets.
\end{proof}
Thus there are only four or six Pareto vertices to compare. A tie in
weighted value means taking a union of center families, not averaging
their table entries. For instance a globally sharp singleton at a fixed
row need not be eligible at the same center as another row's singleton.
Fixed-center pair compatibility is therefore not a global pair theorem.

\begin{corollary}[How many global bounds can be sharp?]\label{cor:thirty}
At most thirty of the thirty-seven global individual bounds can hold as
equalities in one presentation. A presentation attaining thirty exists
if and only if all six margins equal $S/2$.
\end{corollary}
\begin{proof}
At its center, the three double gaps and triple gap are never globally
minimal. At each leaf its double flip not containing the return index
is never globally minimal, by the strict comparisons in
Proposition~\ref{prop:globalbounds}. These seven distinct exclusions
leave at most thirty. Equality forces all twelve singleton gaps to be
globally minimal. The center singletons force $n_1=n_2=n_3=t$.
A leaf-return bound is then at least $\max(t,S-t)$, while its global
bound is $\min(t,S-t)$; hence $t=S/2$. Conversely, at uniform margins
the zero allocation has nine sharp interactions, twelve sharp singletons,
six sharp doubles and three sharp leaf triples, totaling thirty.
\end{proof}

\section{All weighted minimizers, including zero weights}\label{sec:optima}
The allocation theorem computes the value, but a zero coefficient may
leave entire non-Pareto directions uncharged. We now keep those directions
and classify every minimizer.

Fix a center. Read the excess column of Table~\ref{tab:resources} as a
linear expression in $\delta,\xi,y,e_Y$, where $e_Y=Y-\kappa$. Collecting
the coefficients after weighting defines $P_i,Q_{ij},W_i,\eta$ by
\begin{equation}\label{eq:collected}
 C_\omega-\sum_o\omega_o\ell_{r,o}
 =\sum_iP_i\delta_i+\sum_{i\ne j}Q_{ij}\xi_{ij}
                     +\sum_iW_i y_i+\eta e_Y.
\end{equation}
All are nonnegative. This is an explicit definition from a table with
thirty-seven entries; it requires no optimization. In particular
$W_i=\sum_{o\in\mathcal G_{r,i}}\omega_o$ and
$\eta=\omega_{D(r,[3])}+\sum_i\omega_{D(L_i,\{j,k\})}$.
For example $P_i$ sums the weights in precisely the rows whose excess
contains $\delta_i$, each with its displayed multiplicity. Set
\begin{equation}\label{eq:weights}
 m=\min_iW_i,\quad c_i=W_i-m,\quad \lambda=\eta+m,\quad
 I=\{i:c_i=0\},\quad J=\{i:c_i>0\}.
\end{equation}
Subtracting $B_r$ in \eqref{eq:branchvalue} gives the nonnegative residual
\begin{equation}\label{eq:residual}
 R_r(\theta)=C_\omega(T)-B_r
 =\sum_iP_i\delta_i+\sum_{i\ne j}Q_{ij}\xi_{ij}
                  +\sum_i c_i y_i+\lambda(Y-\kappa).
\end{equation}

\begin{theorem}[Complete minimizing presentations]\label{thm:argmin}
Let $\mathcal R_* =\{r:B_r=B\}$ be the winning centers. All global
minimizers are obtained as follows. Choose $r\in\mathcal R_*$ and any
hidden center state $h$. Choose $\theta\in\cF_r$ satisfying
\begin{equation}\label{eq:zeros}
 P_i\delta_i=0,\quad Q_{ij}\xi_{ij}=0,\quad c_i y_i=0,
                   \quad\lambda(Y-\kappa)=0.
\end{equation}
Pack using \eqref{eq:packing}, undo the complements, and restore arbitrary
observable affine terms and any energy-preserving redistribution of cells.
For nonnegative presentations intersect these table families with the
thirty-six cell inequalities. This intersection is nonempty.
\end{theorem}
\begin{proof}
For a presentation at center $r$,
$C_\omega-B=(B_r-B)+R_r(\theta)$ is a sum of nonnegative terms.
Equality forces a winning center and every term in \eqref{eq:residual}
to vanish. Conversely these conditions, together with exact feasibility,
give equality. The normal form is exhaustive by
Theorem~\ref{thm:coordinates}; the nonnegative packing proves attainment.
\end{proof}
The three product-zero conditions each select one of three zero factors;
the saturation condition selects one of seven zero residuals. Thus at
most $3^3\cdot7=189$ closed linear polyhedra cover each essential
minimizing set. This is a covering bound, not an irredundant chart count.
It explains the possible nonconvexity in familiar polyhedral terms.

\subsection{What the coordinates omit}
The thirty-six cells map onto sixteen energy coefficients: one constant,
six unary and nine pair coefficients. This map is onto because any edge
table supplies its mixed coefficient, vertex unary terms can be placed on
incident edges, and constants on any edge. Its kernel therefore has
dimension twenty. Concretely, eight directions redistribute constants
from an edge to a chosen anchor edge, and
$\sum_v(\deg(v)-1)=12$ redistribute vertex unary terms among incident
edges. They are independent by their constant and unary coefficients.
Together with the four observable-affine freedoms, they give a
twenty-four-dimensional affine table family over each essential tuple.
These freedoms are not required to preserve nonnegative cells; for that
domain one takes the indicated intersection.

The resource vector recovers the essential coordinates at a known center.
Put $\zeta_i=D(L_i,\{i\})-n_i$. Then
\begin{equation}\label{eq:inverse}
 d_i=(\zeta_j+\zeta_k-\zeta_i)/2,\quad
 \xi_{ij}=|J_{X_iZ_j}|-n_j-d_i,\quad
 y_i=|J_{Z_jZ_k}|-f_i-d_i.
\end{equation}
Thus the normal form does not hide any further essential parameter.

\begin{proposition}[Compactness and components]\label{prop:topology}
At a winning center the essential optimal set is compact exactly when
all $P_i>0$, all $Q_{ij}>0$ and $\lambda>0$. In that case it is the
simplex face $\delta=\xi=0$, $\sum_{i\in I}y_i=\kappa$, $y_J=0$.
In every case it is contractible. The full signed-table and
nonnegative-table optimal sets each have exactly $8|\mathcal R_*|$
connected components, one for each $(r,h)$; every component is contractible.
The resource-image optimal set has $|\mathcal R_*|$ contractible components.
\end{proposition}
\begin{proof}
Strict positivity of these coefficients makes \eqref{eq:zeros} force
exactly the displayed compact face. If $P_i=0$, increase only $\delta_i$
from an allocation vertex; if $Q_{ij}=0$, increase only $\xi_{ij}$.
All products retain a zero factor and at least one $y$ remains zero, so
both rays are feasible and optimal. If $\lambda=0$ then $\eta=m=0$;
increase $y_i=\kappa+t$ on a minimum-weight index, keeping the others
zero. This is another unbounded optimal ray.

Project any optimal tuple to $\delta'=\xi'=0$ and
$y'=\kappa y/Y$ if $\kappa>0$, or $y'=0$ otherwise.
Linear interpolation to this point stays feasible. Every zero $\xi$
factor persists; a zero $d_i$ entails $\alpha_i=\delta_i=0$ and
persists. A zero $d_i-a_i$ entails $d_i=\alpha_i=a_i$; zero $y_i$
persists under scaling; a zero $Y-K$ entails $Y=K=\kappa$ and
persists as well. The linear optimality conditions remain true.
The map fixes the optimal Pareto face and is a continuous deformation
retraction. For tables, interpolate to the packing of this projected
tuple. Essential coordinates follow the same path; all affine and
kernel freedoms vanish at the end. Nonnegative endpoints give a
nonnegative path. This proves contractibility for each fixed $(r,h)$ family.

Each even-row optimizer is unique, so its assignment remains unchanged
in a neighborhood of a feasible finite table. The optimizer assignment is a continuous
map to a finite discrete set, and cannot change on a connected set.
All eight hidden complements for every winning center are realized.
This proves the physical component count.
Finally at row $q$ consider
\[
 D(q,\{j,k\})-D(q,\{j\})-D(q,\{k\}).
\]
At the center all three such differences are positive hidden interactions;
at a leaf exactly two are negative. No hidden interaction can vanish
because $D_{jk}\ge f_i>0$. Hence the resource vector determines its
center locally continuously. Formula~\eqref{eq:inverse} gives the
continuous inverse within each center, proving the last assertion.
\end{proof}
Literal table components remain unbounded even when their essential
coordinates are compact: adding a positive constant to an edge preserves
all resources and margins and keeps cells nonnegative.

\subsection{Ties between centers and the need for a union}
Let $\mathcal V$ be the four or six Pareto vertices from
Theorem~\ref{thm:global}. Then $B=\min_{v\in\mathcal V}\omega\cdot v$.
For a proposed nonempty tied vertex set $U$, its exact weight region is
\[
 \omega\ge0,\qquad \omega\cdot(v-v_0)=0\ (v\in U),\qquad
 \omega\cdot(u-v_0)>0\ (u\in\mathcal V\setminus U),
\]
where $v_0\in U$. Some such regions may be empty. Once the actual
minimizing vertices are identified, Theorem~\ref{thm:argmin} supplies
all extra zero-weight directions. No tie-breaking is necessary.
With strictly positive weights every essential optimal component is a
point, segment or triangle. Some objectives with zero weights still
satisfy the compactness criterion.

For a concrete nonconvex example, take $S=2$ and uniform margins $1$.
At center $000$ let $d=(1,0,0)$ and $y=0$, and compare two tuples with
$(\xi_{23},\xi_{32})=(1,0)$ and $(0,1)$, all other $\xi=0$.
With only $|J_{Z_1Z_3}|$ weighted, both are optimal. Their midpoint
violates $d_1\xi_{32}\xi_{23}=0$, so it no longer has the required
margins. Convex averaging is not a valid replacement for the union.

\section{Exact distances and sharp stability}\label{sec:stability}
All distances in this section first concern the twelve essential
coordinates with their ordinary, unweighted $\ell_1$ or $\ell_\infty$
norm. Distances between literal tables are addressed separately.
Fix a center and let $\cA_r=\{\theta\in\cF_r:R_r(\theta)=0\}$.

Let $u$ collect the nine $\delta,\xi$ coordinates and $a^\omega$
their coefficients $P,Q$. A coordinate is \emph{charged} when its
coefficient is positive. Define
\[
 U_1=\sum_{j:a^\omega_j>0}u_j,\quad
 U_\infty=\max_{j:a^\omega_j>0}u_j,\quad
 m_I=\sum_{i\in I}y_i,\quad m_J=\sum_{i\in J}y_i,\quad N_I=|I|.
\]
We call $y_I$ the \emph{good} and $y_J$ the \emph{bad} triangle coordinates;
$m_I$ and $m_J$ are the good and bad masses. An empty maximum or sum is zero. Since a minimum $W_i$ exists, $N_I\ge1$.

\begin{theorem}[Nearest optimal coordinates]\label{thm:distance}
For every $\theta\in\cF_r$, both distances are attained, and
\begin{equation}\label{eq:d1}
 \dist_1(\theta,\cA_r)=
 \begin{cases}U_1+m_J+|m_I-\kappa|&\lambda>0,\\
 U_1+m_J+(\kappa-m_I)_+&\lambda=0.
 \end{cases}
\end{equation}
For $\dist_\infty$, let $t_*$ be the maximum of
\[
 \max_{i\in J}y_i,\qquad (\kappa-m_I)_+/N_I,
\]
and, when $\lambda>0$, also of
\[
 \frac{(\sum_{i\in I'}y_i-\kappa)_+}{|I'|}
       \quad(\varnothing\ne I'\subseteq I).
\]
Then
\begin{equation}\label{eq:dinf}
 \dist_\infty(\theta,\cA_r)=\max(U_\infty,t_*).
\end{equation}
These are distances to the exact, possibly nonconvex set $\cA_r$.
\end{theorem}
\begin{proof}
Optimality forces charged $u$ and bad $y_J$ to zero. Good $y_I$ must
sum to $\kappa$ if $\lambda>0$, or at least $\kappa$ if $\lambda=0$.
This immediately gives \eqref{eq:d1}. At radius $t$ the good coordinates
may lie in $[(y_i-t)_+,y_i+t]$. For $\lambda>0$ their sum can equal
$\kappa$ exactly when
\[
 \sum_{i\in I}(y_i-t)_+\le\kappa\le m_I+N_I t.
\]
The left inequality is equivalent to all the displayed nonempty-subset
inequalities, since a positive-part sum is the maximum over subset sums.
For $\lambda=0$ only the right inequality is needed. These are the
claimed lower bounds and the nearest points in the outer linear set.

They are also feasible for the response. Retain every uncharged $u$ and
zero every charged $u$ and bad $y$. For $\ell_1$ remove or add just the
required good mass; for $\ell_\infty$ choose it in the intervals above,
filling from their lower endpoints if a fixed sum is required. When
$\lambda=0$, retain good values and increase only if their total is
below $\kappa$. All $u$ changes are decreases, so each product zero
persists. If the new $Y=\kappa$, saturation follows from $Y-K=0$
when $K\ge0$, or from $y=0$ when $K<0$.
If $\lambda=0$ and the new $Y>\kappa$, a bad coordinate supplies a
zero when $J\ne\varnothing$. When $J=\varnothing$ the $y$ coordinates
are unchanged; every old zero in the saturation condition either
persists there or was $d_i-a_i=0$, which forces
$d_i=\alpha_i=a_i$ and is unchanged. Thus the outer nearest points
are in $\cF_r$ and attain both distances.
\end{proof}

\subsection{What a prescribed deficit permits}
Define
\[
 \rho=\max(\{0\}\cup\{1/a^\omega_j:a^\omega_j>0\}),\qquad
 \beta=\begin{cases}1/\lambda&\lambda>0,\\0&\lambda=0,\end{cases}
 \qquad \Lambda=\max(\rho,\beta).
\]
For $s\ge0$, let $H_\nu(s)$ be the largest distance $\dist_\nu(\theta,\cA_r)$
among feasible tuples with $R_r(\theta)\le s$.
These are worst-case distances, rather than a claim about an arbitrary
chosen repair algorithm.

\begin{theorem}[Attained all-budget stability bounds]\label{thm:moduli}
If $J=\varnothing$, then $H_1(s)=H_\infty(s)=\Lambda s$.
Otherwise set $\chi=\min_{i\in J}c_i>0$ and
$q_0=\max(\rho,1/(\chi+\lambda))$. Then
\begin{align}
 H_1(s)&=\max\{\Lambda s,\ 2\min(\kappa,s/\chi)
                       +q_0(s-\chi\kappa)_+\},\label{eq:h1}\\
 H_\infty(s)&=\max\{\Lambda s,\ \min(\kappa,s/\chi)
                       +(s-\chi\kappa)_+/(\chi+\lambda)\}.\label{eq:hinf}
\end{align}
Every maximum is attained, including at zero coefficients and ties among the $W_i$.
\end{theorem}
\begin{proof}
Put $e_Y=Y-\kappa\ge0$. Then $m_J\le\kappa+e_Y$ and
$R_r\ge\sum a^\omega_j u_j+\chi m_J+\lambda e_Y$.
In \eqref{eq:d1}, the $y$ contribution is $\max(e_Y,2m_J-e_Y)$ for
$\lambda>0$ and $\max(m_J,2m_J-e_Y)$ for $\lambda=0$.
Charged $u$ yields at most $\rho$ times its cost. Good excess yields
rate $1/\lambda$ when charged. For the term $2m_J-e_Y$, reduce $e_Y$ to
$(m_J-\kappa)_+$; this increases distance and cannot increase cost.
Up to $m_J=\kappa$, each unit transferred from good to bad mass costs
$\chi$ and produces distance $2$. Beyond it, another unit costs
$\chi+\lambda$ and produces distance $1$.

Thus, apart from the alternative $\Lambda s$, $H_1(s)$ is the value of a
budget allocation between a linear option of rate $\rho$ and a concave
piecewise-linear option of rates $2/\chi$ on $[0,\chi\kappa]$ and
$1/(\chi+\lambda)$ afterwards. The elementary allocation rule is this: if $\phi(t)$ has slope $a$ up to
$t=\tau$ and slope $b\le a$ afterwards, maximizing
$\rho(s-t)+\phi(t)$ over $0\le t\le s$ uses $t=0$ when
$\rho\ge a$, $t=s$ when $\rho\le b$, and $t=\min(s,\tau)$
otherwise. On each interval the objective has constant slope, so its maximum
is at the indicated endpoint. Applying this rule gives the following cases.
If $\rho\ge2/\chi$, spending everything on a charged $u$ ray
dominates the transfer path. Otherwise transfers are preferable on
the first segment; after its endpoint the better of a charged $u$
ray and continued bad mass has rate $q_0$. Comparing this broken
line with the all-ray alternative $\Lambda s$ gives \eqref{eq:h1}.
When $\lambda=0$, the extra term $m_J$ gives rate $1/\chi$ per unit
of budget assigned to bad mass. The transfer option gives at least this rate
everywhere: its slopes are $2/\chi$ and then $1/\chi$. Thus the extra
term cannot improve that option, even when budget is shared with a charged
$u$ coordinate. If $J$ is empty there is no transfer term. Only charged
$u$ and, when $\lambda>0$, good excess contribute, giving $\Lambda s$.

For $\dist_\infty$, the good-mass deficiency is at most $m_J$ because
$\kappa-m_I=m_J-e_Y\le m_J$ and $N_I\ge1$. Every good-excess subset term
is at most $(m_I-\kappa)_+\le e_Y$. Charged coordinates give at most
$\rho s$, and good excess at most $s/\lambda$ when $\lambda>0$.
A bad coordinate of size $t$, or total bad mass $m_J=t$, requires
$e_Y\ge(t-\kappa)_+$ and hence cost at least
$\chi t+\lambda(t-\kappa)_+$. Inverting this increasing two-piece
function gives $s/\chi$ before the transfer is exhausted, and
$(s+\lambda\kappa)/(\chi+\lambda)$ after it. This is the second
term of \eqref{eq:hinf}; charged coordinates and good excess supply
the competing $\Lambda s$.

To attain the bounds choose a good index $i$ and, if needed, a bad
index $j$ of cost $\chi$. Start with $u=0$, $y_i=\kappa$ and
other $y$ zero. A best charged coordinate ray attains $\rho s$;
good excess $y_i=\kappa+s/\lambda$ attains $s/\lambda$ when
$\lambda>0$. Transfer $s/\chi$ from $i$ to $j$ up to
$s=\chi\kappa$. Thereafter either increase only $y_j$ with
rate $1/(\chi+\lambda)$, or keep $y_j=\kappa$ and spend the
remaining budget on a best charged coordinate. Choose the larger
of these distances. Each single $\delta$ or $\xi$ ray preserves
all product zeros, and at most two $y$ coordinates are nonzero,
which preserves saturation. These are exact feasible constructions,
so the outer bounds are attained. With zero objective, every tuple
is optimal and both moduli are zero.
\end{proof}

\begin{corollary}[Best linear constants]\label{cor:linear}
The smallest $C_1,C_\infty$ in $\dist_\nu\le C_{\nu}R_r$ are
\[
\begin{array}{c|cc}
\text{case}&C_1&C_\infty\\\hline
J=\varnothing&\Lambda&\Lambda\\
J\ne\varnothing,\ \kappa>0&\max(\Lambda,2/\chi)&\max(\Lambda,1/\chi)\\
J\ne\varnothing,\ \kappa=0,\ \lambda>0&\Lambda&\Lambda\\
J\ne\varnothing,\ \kappa=0,\ \lambda=0&\max(\rho,1/\chi)&\max(\rho,1/\chi).
\end{array}
\]
\end{corollary}
\begin{proof}
Take the largest ratio of \eqref{eq:h1} and \eqref{eq:hinf} to $s$.
All displayed slopes are attained by the constructions in the proof;
when $\kappa>0$, transfers attain their initial slopes for arbitrarily
small positive budgets.
\end{proof}

\begin{example}[A stability calculation by hand]
Use the data of Example~\ref{ex:allocation}, so $\kappa=7$.
Weight only the three triangle interactions, by $1,2,3$ in opposite-index
order. Then $P=(1,2,3)$, $Q=0$, $W=(1,2,3)$, $\eta=0$,
$\lambda=1$, $I=\{1\}$ and $\chi=1$.
The optimal allocation puts all mass at $y_1=7$.
For $0\le s\le7$, moving mass $s$ to $y_2$ costs exactly $s$ and
has distance $\dist_1=2s$, $\dist_\infty=s$. For $s>7$, a charged
$\delta_1$ ray is the better $\ell_1$ continuation, giving
$H_1(s)=s+7$, while $H_\infty(s)=s$ throughout. Thus
$H_1(s)=2s$ up to $7$, then $s+7$; the factor two comes from
removing mass at one coordinate and adding it at another.
\end{example}

\subsection{Tied centers and a sharp threshold}
Let $g_r=B_r-B$ and $\Delta_* =\min\{g_r:g_r>0\}$, with
the empty minimum $+\infty$. At its actual center a presentation has
global deficit
\begin{equation}\label{eq:globaldeficit}
 \varepsilon(T)=g_r+R_r(\theta).
\end{equation}
Thus the global $s$-sublevel is the disjoint union of local sublevels
$R_r\le s-g_r$ for centers with $g_r\le s$, with all hidden
complements and affine/kernel freedoms restored. In particular,
$\varepsilon<\Delta_*$ forces a winning center. Below this threshold
the exact worst distance to a same-center global optimum is
$\max_{r\in\mathcal R_*}H_{r,\nu}(s)$. This includes tied winners.
At $s=\Delta_*$ a losing center's local minimum enters, so the
strict threshold is necessary. Above it, the same-center formulas
measure distance to a local optimum and need not describe distance
to the global optimal set.

\subsection{From essential coordinates to resources and cells}
At a winning center, choose an $\ell_1$-nearest optimal tuple when
using $\dist_1$ and an $\ell_\infty$-nearest tuple when using $\dist_\infty$.
They may be different tuples. The resource table has coefficients zero
or one, with column $\ell_1$ sums $11,9,9$ for $\delta,\xi,y$.
It follows for the first choice that
\[
 \|V(T)-V(T'_1)\|_\infty\le \dist_1,\qquad
 \|V(T)-V(T'_1)\|_1\le11\dist_1.
\]
For literal signed cells lift a chosen correction by
$T'=T+\operatorname{Pack}(\theta')-\operatorname{Pack}(\theta)$.
Here both packings use the same observed complement $r$, hidden complement
$h=B(r)$ and the corresponding permutations of cells within each physical edge.
This retains the entire original affine/kernel remainder. The packing
has column $\ell_1$ sums $3,3,1$, and its cell maximum norm is at most
the parameter $\ell_1$ norm and at most twice the parameter maximum
norm. Distances to the full signed optimal table set therefore satisfy
\[
 d_{\mathrm{cell},1}\le3\dist_1,\qquad
 d_{\mathrm{cell},\infty}\le\min(\dist_1,2\dist_\infty).
\]
The minimum here combines separate existence bounds, not one universal
property of an arbitrary repair output.

If the original cells are nonnegative, add to each edge of a signed lift
the least nonnegative constant that removes any negative cell. This keeps
all margins and resources but changes the recorded affine remainder.
The resulting separate bounds are
\[
 d_{\mathrm{cell},1}\le9\dist_1,\qquad
 d_{\mathrm{cell},\infty}\le\min(2\dist_1,4\dist_\infty).
\]
For the first estimate, charged $\delta,\xi$ only decrease. A spoke's
change has the form $[0,-b/2,-a,-b/2]$ with $a,b\ge0$.
Its correcting constant lies between zero and $\max(b/2,a)$;
convexity bounds the sum of absolute cell changes by $3a+b$.
Summing spokes gives $6\sum|d\delta|+5\sum|d\xi|$.
A triangle changes one cell and its repaired cost is at most three
times that change, giving a total at most
$9\sum|d\delta|+5\sum|d\xi|+3\sum|dy|\le9\dist_1$.
For the maximum norm the repair at most doubles the packing difference.
These physical upper bounds are not asserted sharp.

There is no all-deficit global resource bound for arbitrary zero weights.
For example take $S=10$, all near-zero faces $2$ and opposite faces $8$,
and weight only $|J_{X_1Z_2}|$. The winning center is $101$, with value
$2$, while the other center values are $8$. At center $000$ choose
$\delta=(0,0,t)$, $\xi=y=0$, $t\ge0$. Here $\alpha=(6,6,6)$,
so these are feasible and always have deficit $6$. At row $000$ their
relative second difference for hidden coordinates $1,2$ is $14+t$;
at every global optimum it is $-D_{12}\le-2$. The resource distance
to the whole global optimal set is therefore at least $16+t$ in
$\ell_1$ and $(16+t)/3$ in $\ell_\infty$. It is unbounded at fixed
deficit. Similarly no uniform bound independent of the positive weight
gaps can hold: as $\chi\downarrow0$, the transfer slopes diverge.
At an exact tie the optimal set enlarges; zero coefficients must be
retained, rather than divided by or perturbed away.

\section{Scope, further extensions, and assurance}\label{sec:scope}
\subsection{Exact mathematical scope and further questions}
The results concern the literal labelled Sun with finite Boolean pair
tables and six strictly positive common-opposite-sum face margins.
They classify presentations modulo observable affine terms, rather than
presentations of one fixed absolute response. Lower statements allow signed
real cells; explicit constructions are nonnegative, and rational data and
allocations give rational tables. No arbitrary-graph classification,
larger-boundary theorem or zero-margin extension is asserted here.
The canonical norms refer to the twelve specified parameters. The resource
and literal-cell consequences have their separately stated quantifiers.

The remaining questions include the structure at zero face margins,
constraints fixing the absolute response or original cells, and comparable
explicit geometry on larger graphs. The cellwise-noise theory developed
elsewhere in the project is a complementary investigation, not a premise
of the present stability theorem. A prescribed noisy table and a near-optimal
weighted presentation are different problems. Neither is substituted for
the other in this paper.

\subsection{Proof coverage and trust base}
The argument is self-contained: optimizer exchange, the full odd-state
residual calculation, the resource table and allocation, the exact argmin
conditions and feasible nearest-point constructions appear in the text.
The hand proof replaces a historical finite enumeration of optimizer assignments. The
normal-form proof supplies the exact premise needed by the later theorems;
it does not treat an older software catalogue as a classification theorem.
Finite exact computations in the supporting package test the printed
formulas, constructions, interfaces and selected adverse cases. They are
diagnostics, not proofs over all real inputs. The general claims rest on
the written analytical arguments. No completed proof-assistant formalization
or qualified human mathematical examination is recorded. All principal
results retain candidate status under AIM-R v2.5 \cite{AIMR}.

\subsection{AI assistance and the human role}
AI assistance was substantive. OpenAI GPT-based systems through Codex and
Anthropic Claude contributed to discovery, derivation, proof reconstruction,
software, criticism and exposition in the preceding investigations.
Codex consolidated the manuscript and supporting records. These AI reviews
have differing but sometimes shared project exposure; agreement among them
is not human peer review or independent mathematical certification.
The report records exact review scope and exposure, including the separate
release-package-only exposition audit. Such an AI audit is a prospective
readability assessment, not evidence that a human has understood the work.

Robert Barritz directed the research and its review process and is
responsible for release decisions and diligent correction. His involvement
does not supply specialist verification. No human mathematician has examined
this work. The supplied record distinguishes this fact from the underlying
written proof and software evidence.

\subsection{Reproduction, reuse and corrections}
The intended support file is
\texttt{RT\_SUN\_RESOURCE\_GEOMETRY\_20261021\_V3\_SUPPORT.zip}.
It contains this identical PDF, editable \LaTeX{} sources, exact rational
software, quick and deeper diagnostic routes, the claim-to-premise map,
literature audit, Public Research Assurance Record, Research Control Sheet,
and Verification and Reproducibility Report. The exact manifest binds the
edition. The paper and its supporting record share DOI
\href{https://doi.org/10.5281/zenodo.23543231}{10.5281/zenodo.23543231}.
The software uses Python's standard library and exact rational arithmetic.
The author-side local diagnostics use Python 3.12 on a CPU, with no GPU or numerical
solver; no floating-point classification predicate is used. PDF production
uses \LaTeX{} and Poppler rendering. AI-service inference resources were
not measured and are not included in the local run costs.
Construction, expected output and run scope are explained in the support;
host-specific execution details remain there.

Original material is offered under CC0 1.0, subject to any third-party
rights. External literature is cited and linked rather than redistributed.
Material corrections or readability objections can be reported at
\url{https://tally.so/r/XxVr7O}. The correction record follows the adopted
AIM-R process. Repository publication, if later authorized, would not
upgrade candidate results to established status.

\end{document}